\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{02d39828150963efd30d873a12365354198aba637370d82168c7a7e2b3b831fa}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\card}[1]{\##1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Vo}{V_1}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\spn}{span}

\title{First intrinsic volumes: a cut bound for hypergraph placements and the growth when a point is added}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{First intrinsic volumes: hypergraph cuts and added points}

\hypersetup{
  pdftitle={First intrinsic volumes: a cut bound for hypergraph placements and the growth when a point is added},
  pdfauthor={Yifeng Li},
  pdfsubject={For weighted hypergraphs on k vertices with points at the incidences, a cut with ceil(k/2) vertices bounds the weighted sum of first intrinsic volumes V\_1 of the edges by transport costs up to a slope that vanishes for regular weights on edges of size at least three once k >= 447. Adding a point p to a compact convex set K of dimension d >= 1 that contains a neighbourhood of the origin in its linear span raises V\_1 by at most C\_d |K°| |p|\textasciicircum(d+1) with the best constant C\_d, and by an amount fixed up to an explicit factor when p is orthogonal to K. We also bound V\_1 of four points from below. All statements are proved in Lean 4.},
  pdfkeywords={first intrinsic volume, mean width, convex bodies, polar body, hypergraphs, cuts, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For weighted hypergraphs on $k$ vertices with points at the incidences, a cut with $\lceil k/2\rceil$ vertices bounds the weighted sum of first intrinsic volumes $\Vo$ of the edges by transport costs up to a slope that vanishes for regular weights on edges of size at least three once $k\ge447$. Adding a point $p$ to a compact convex set $K$ of dimension $d\ge1$ that contains a neighbourhood of the origin in its linear span raises $\Vo$ by at most $C_d|K^\circ|\,\|p\|^{d+1}$ with the best constant $C_d$, and by an amount fixed up to an explicit factor when $p$ is orthogonal to $K$. We also bound $\Vo$ of four points from below. All statements are proved in Lean~4.
\end{abstract}


This note registers the four theorems of batch \texttt{B0121} of \cite{clarelab2026math}. They
concern the first intrinsic volume of finite point sets and of convex bodies to which a point is
added. Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $n\in\N$ the space $\R^n$ carries its standard inner product $\ip\cdot\cdot$ and norm
$\|\cdot\|$, and $\gamma_n$ is the standard Gaussian measure on $\R^n$.

\emph{First intrinsic volume.} For a nonempty bounded set $K\subseteq\R^n$ let
$h_K(g)=\sup\{\ip xg : x\in K\}$ and
\[
  \Vo(K)=\sqrt{2\pi}\int_{\R^n}h_K(g)\,d\gamma_n(g).
\]

\emph{Polar volume.} For $K\subseteq\R^n$ let $L=\spn K$ be its linear span and $\dim K=\dim L$.
The polar of $K$ in $L$ is $K^\circ=\{v\in L : \ip xv\le1\text{ for all }x\in K\}$, and $|K^\circ|$
is its volume for the Lebesgue measure of the Euclidean space $L$. For $d\in\N$ let
\[
  C_d=\Bigl(\frac d{d+1}\Bigr)^{d+1}\frac{\Gamma\bigl(\frac{d+1}2\bigr)}{\pi^{(d-1)/2}},
  \qquad
  C_d^\perp=\frac{\Gamma\bigl(\frac{d+2}2\bigr)}{(d+1)\,\pi^{d/2}}.
\]

\emph{Hypergraph placements.} Let $k\ge2$ and $n\in\N$, let $W$ assign a real number $W(S)\ge0$ to
each subset $S\subseteq[k]=\{1,\dots,k\}$, and let $x_{S,i}\in\R^n$ be points for $S\subseteq[k]$
and $i\in[k]$. For $A\subseteq[k]$ and $y,z\in\R^n$ let
\[
  H=\sum_{\card S\ge2}W(S)\,\Vo\bigl(\{x_{S,i} : i\in S\}\bigr),\qquad
  U_A(y,z)=\sum_{S}W(S)\Bigl(\sum_{i\in S\cap A}\|x_{S,i}-y\|+\sum_{i\in S\setminus A}\|x_{S,i}-z\|\Bigr),
\]
and let $d_i=\sum_{S\ni i}W(S)$ for $i\in[k]$ and $I_3=\sum_{\card S\ge3}\card S\,W(S)$.

\needspace{8\baselineskip}
\begin{theorem}[A cut bound for first intrinsic volumes of incidence placements of weighted hypergraphs]\label{thm:cut}
\leavevmode
\begin{enumerate}
\item Let $k$, $n$, $W$ and $x$ be as above with $W(S)=0$ whenever $\card S<2$. There is
  $A\subseteq[k]$ with $\card A=\lceil k/2\rceil$ such that for all $y,z\in\R^n$
  \[
    H-U_A(y,z)\le\max\Bigl(0,\ \sqrt{\frac k{2(k-1)}}\,\Bigl(\sum_{i=1}^kd_i^2\Bigr)^{1/2}
    -\frac{2-\sqrt3}8\,I_3\Bigr)\,\|y-z\|.
  \]
\item Let $k\ge447$, and let $n$, $W$ and $x$ be as above with $W(S)=0$ whenever $\card S\le2$
  and $d_1=\dots=d_k$. There is $A\subseteq[k]$ with $\card A=\lceil k/2\rceil$ such that
  $H\le U_A(y,z)$ for all $y,z\in\R^n$.
\end{enumerate}
\end{theorem}
% Lean: B0121.R0292 (B0121/Verify.lean)

\begin{theorem}[The first intrinsic volume of a convex body grows by at most $C_d|K^\circ|\,\|p\|^{d+1}$ when a point $p$ is added, and $C_d$ is the best constant]\label{thm:increment}
\leavevmode
\begin{enumerate}
\item Let $n\in\N$ and let $K\subseteq\R^n$ be compact and convex with $d=\dim K\ge1$, and let
  there be $r>0$ such that every $v\in\spn K$ with $\|v\|<r$ lies in $K$. Then every $p\in\R^n$
  satisfies
  \[
    \Vo\bigl(\conv(K\cup\{p\})\bigr)-\Vo(K)\le C_d\,|K^\circ|\,\|p\|^{d+1}.
  \]
\item For every $d\ge1$ and every real $c<C_d$ there are a set $K\subseteq\R^d$ as in (a) with
  $n=d$ and $\dim K=d$ and a point $p\in\R^d$ with
  \[
    \Vo\bigl(\conv(K\cup\{p\})\bigr)-\Vo(K)>c\,|K^\circ|\,\|p\|^{d+1}.
  \]
\end{enumerate}
\end{theorem}
% Lean: B0121.R0293 (B0121/Verify.lean)

\begin{theorem}[Adding a point orthogonal to a convex body]\label{thm:orthogonal}
Let $n\in\N$, let $K\subseteq\R^n$ be compact and convex with $d=\dim K\ge1$, and let $r>0$ be such
that every $v\in\spn K$ with $\|v\|<r$ lies in $K$. Let $u\in\R^n$ satisfy $\|u\|=1$ and
$\ip xu=0$ for all $x\in K$, and let $s>0$. Then
\[
  \Bigl(1+\Bigl(\frac{2s}r\Bigr)^2\Bigr)^{-d/2}C_d^\perp\,|K^\circ|\,s^{d+1}
  \le\Vo\bigl(\conv(K\cup\{su\})\bigr)-\Vo(K)\le C_d^\perp\,|K^\circ|\,s^{d+1}.
\]
\end{theorem}
% Lean: B0121.R0294 (B0121/Verify.lean)

\begin{theorem}[A lower bound for the first intrinsic volume of four points $a\pm x$, $b$, $h$ by mean distances to $a\pm x$]\label{thm:four}
Let $n\in\N$, $a,x,b,h\in\R^n$ and $0<\lambda<1$ with
$\|x\|^2\|h-b\|^2-\ip x{h-b}^2>0$, and let
$\Lambda=\bigl(\|x\|^2\|h-b\|^2-\ip x{h-b}^2\bigr)^{1/2}$, $J=b+\lambda(h-b)$,
$f(q)=\frac12\bigl(\|q-(a+x)\|+\|q-(a-x)\|\bigr)$ for $q\in\R^n$ and
$\mu=\Vo(\{a+x,a-x,b,h\})$. Then
\[
  \mu\ge f(b)+f(h)-\frac{4\|J-a\|^3}{27\,\Lambda\,\lambda(1-\lambda)},
\]
and if moreover $\ip{J-a}x=0$ and $\ip{J-a}{h-b}=0$, then
\[
  \mu\ge f(b)+f(h)-\frac{\|J-a\|^3}{3\pi\,\Lambda\,\lambda(1-\lambda)}.
\]
\end{theorem}
% Lean: B0121.R0295 (B0121/Verify.lean)

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:cut}.} For weights $W$ of nonempty support and placements whose points have
positive diameter, \cite[Definition~6.16, p.~115]{ZhouSpectral} defines the sums $H$ and $U_A(y,z)$
above, with the mean width $\mu(S)=\sqrt{2\pi}\,\mathbb E\max_{y\in S}\ip gy$ of
\cite[Theorem~3.15(3), pp.~55--56]{ZhouSpectral} in place of $\Vo(S)$. Definition~6.18 there,
pp.~116--117, defines the threshold $b_A(x)=\sup_{y\ne z}\max(H-U_A(y,z),0)/\|y-z\|$ and the
lower bound $L_{HG}(W)=\sup_x\min_{A\in B_k}b_A(x)$ over the cuts
$B_k=\{A\subseteq[k] : k/3<\card A\le2k/3\}$, p.~117 bounds $b_A(x)$ by the cut weight of $A$, and
Corollary~6.20, p.~118, proves that $L_{HG}(W)$ is at most the asymptotic circuit exponent of the
weighted hypergraph tensor of $W$ over every field. Section~8.1, p.~148, asks whether these
incidence placements can improve on the rank-budget allocation bounds. New are the bound of (a)
on $H-U_A(y,z)$ for one cut with $\lceil k/2\rceil$ vertices, in terms of the weighted degrees
$d_i$ and of $I_3$, and the inequality $H\le U_A(y,z)$ of (b).

\emph{\Cref{thm:increment}.} For convex bodies $M\supseteq K$ in $\R^d$ with the origin in the
interior of $K$, \cite[Section~3, p.~7]{BSMeanWidth} records the identity
$W(M)-W(K)=\frac2{\sigma(S^{d-1})}\int_{K^*\setminus M^*}\|x\|^{-(d+1)}\,dx$ for the mean width
$W$, the polar bodies $K^*$ and $M^*$ and the spherical Lebesgue measure $\sigma$. New are the
bound of (a), for bodies that contain a neighbourhood of the origin in their linear span, and the
optimality of $C_d$ in (b).

\emph{\Cref{thm:orthogonal,thm:four}} are new.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0121} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0121}{\texttt{\rev}}. The file
\path{batches/B0121/B0121/Statements/Main.lean} defines $\Vo$ of a finite family and of a set as
\texttt{B0121.familyIntrinsicVolume} and \texttt{B0121.bodyIntrinsicVolume}, the support function,
$|K^\circ|$ and $\dim K$ as \texttt{B0121.supportFunction}, \texttt{B0121.polarVolume} and
\texttt{B0121.bodyDim}, the sums $H$ and $U_A(y,z)$, the degrees $d_i$ and $I_3$ as
\texttt{B0121.edgeIntrinsicVolumeSum}, \texttt{B0121.cutDistanceSum},
\texttt{B0121.weightedDegree} and \texttt{B0121.largeEdgeIncidence}, the constants $C_d$ and
$C_d^\perp$ as \texttt{B0121.incrementConstant} and \texttt{B0121.orthogonalIncrementConstant},
$f$ as \texttt{B0121.pairMeanDistance}, and the statements of
\cref{thm:cut,thm:increment,thm:orthogonal,thm:four} as the propositions
\texttt{B0121.Statements.HypergraphIncidenceBound},
\texttt{B0121.Statements.IntrinsicVolumeIncrement},
\texttt{B0121.Statements.OrthogonalIntrinsicVolumeIncrement} and
\texttt{B0121.Statements.FourPointIntrinsicVolume}. The file \path{batches/B0121/B0121/Verify.lean}
proves them as the theorems \texttt{B0121.R0292}, \texttt{B0121.R0293}, \texttt{B0121.R0294} and
\texttt{B0121.R0295} and prints their axioms: each of the four depends on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The directory
\path{batches/B0121/B0049} holds unchanged copies of the files of batch \texttt{B0049} on which the
proofs depend. The batch is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}